\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{geometry}
\usepackage{enumitem}
\usepackage{booktabs,longtable,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalize]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}\newcommand{\Q}{\mathbb{Q}}

\title{There is no monostatic simplex in dimension nine}
\author{V.\,R.~Alagappan\\[2pt]\small Indian Institute of Science Education and Research (IISER) Tirupati}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
A convex polytope of uniform density is \emph{monostatic} if it rests in stable
equilibrium on only one of its facets. Conway and Guy asked in which dimensions a
monostatic simplex exists. Dawson, Finbow and Mak showed that none exists in
dimension at most eight and constructed examples in higher dimension, leaving
dimension nine as the one case open in the literature. We prove that there is no
monostatic simplex in dimension nine. A monostatic $d$-simplex forces a rooted tree on
$d+1$ vertices together with $d+1$ facet vectors obeying one inequality per edge.
We show that for every rooted tree on at most ten vertices a positive weighting of
these inequalities is contradictory, because a certain integer quadratic form is
negative definite on the hyperplane $\sum y_i=0$. The $1204$ integer certificates
(all rooted trees on $2$ to $10$ vertices) are checked in exact arithmetic by a
short standard-library script, which also confirms that no tree is missing. The same
certificates give a new proof that no monostatic simplex exists in dimension at most
eight.
\end{abstract}

\section{Introduction}

Let $\Delta\subset\R^d$ be a nondegenerate simplex of uniform density with centroid
$G$. A facet $F$ of $\Delta$ is \emph{stable} if the orthogonal projection of $G$ onto
the affine hull of $F$ lies in the relative interior of $F$: the simplex can then rest on
$F$ on a horizontal table. Every simplex has at least one stable facet (one nearest to
$G$). The simplex is \emph{monostatic} if it has exactly one.

Conway and Guy showed that some tetrahedra are monostatic when the mass is not
uniform, and asked about the homogeneous case
\cite{ConwayGuy1966,GoldbergGuy1969}; see \cite{CFG1991} for the problem in the
context of unsolved problems in geometry. Dawson \cite{Dawson1985} studied
homogeneous monostatic simplices and showed they exist in high dimension, while
Dawson, Finbow and Mak \cite{DFM1998,DF2001} excluded every dimension $d\le 8$;
see also \cite{DF1999}. The recent survey of L\'angi and V\'arkonyi
\cite{LangiVarkonyi2024} records that no monostatic $d$-simplex exists for $d\le8$
and that a monostatic $11$-simplex exists; other summaries state existence from
dimension $10$ onward. In every source we have seen, dimension nine is unresolved.

\begin{theorem}\label{thm:main}
There is no monostatic homogeneous simplex in $\R^9$. More generally, there is none in
$\R^d$ for any $1\le d\le 9$.
\end{theorem}

Hence the least dimension in which monostatic simplices exist is $10$ or $11$,
depending on which of the two existence statements above is correct; the
literature records an explicit example in dimension $11$. We do not settle
dimension $10$; see Remark~\ref{rem:ten}.

The proof has three steps. Section~\ref{sec:reduction} turns a monostatic simplex into a
rooted tree with an inequality on each edge (Proposition~\ref{prop:tree}). Section~\ref{sec:obstruction}
shows that the inequalities are contradictory whenever a weighted quadratic form is
negative definite on a hyperplane (Lemma~\ref{lem:obstruction}). Section~\ref{sec:certificates}
supplies, for each of the $719$ rooted trees on ten vertices, integer weights for which
this holds, verified in exact arithmetic.

\paragraph{Related work.} Papp, Reg\H{o}s, Domokos and Bozóki
\cite{PRDB2023} show that every mono-\emph{unstable} $0$-skeleton (point masses at
the vertices, one \emph{unstable} equilibrium) has at least $11$ vertices in every
dimension. That concerns a different body and a different equilibrium type and does
not imply Theorem~\ref{thm:main}. We are also aware of public, unrefereed claims about
dimension nine posted while this work was in progress \cite{GHpr,GHissue}; our proof
is independent of them.

\section{Facet vectors and the projection criterion}\label{sec:facets}

Let $\Delta=\operatorname{conv}(v_0,\dots,v_d)$ be nondegenerate, $G=\frac1{d+1}\sum_k v_k$,
and let $F_i$ be the facet opposite $v_i$. Let $x_i\in\R^d$ be the outward normal to $F_i$
scaled so that $|x_i|$ is the $(d-1)$-volume of $F_i$. The following are standard.
\begin{enumerate}[label=(\roman*)]
\item $x_i\cdot v_j$ does not depend on $j\ne i$; call it $c_i$.
\item $h:=c_i-x_i\cdot v_i>0$ does not depend on $i$ (it equals $d\operatorname{vol}(\Delta)$).
\item $\sum_{i=0}^d x_i=0$.
\end{enumerate}
Indeed (i) holds because $x_i$ is orthogonal to $v_j-v_k$ for $j,k\ne i$; (ii) because $h$
is $|x_i|$ times the altitude from $v_i$; and (iii) is the divergence theorem for a constant
vector field.

For $y\in\R^d$ with barycentric coordinates $\lambda_k(y)$, testing $y=\sum_k\lambda_k v_k$
against $x_i$ gives $\lambda_i(y)=(c_i-x_i\cdot y)/h$. Let $y_i^*$ be the projection of $G$
onto $H_i=\{y:x_i\cdot y=c_i\}$. Since $\lambda_i(G)=\frac1{d+1}$, we get
$y_i^*=G+s\,x_i$ with $s=h/\bigl((d+1)|x_i|^2\bigr)$, and for $j\ne i$
\[
\lambda_j(y_i^*)=\frac{1}{d+1}\Bigl(1-\frac{x_i\cdot x_j}{|x_i|^2}\Bigr).
\]
As $\lambda_i(y_i^*)=0$, the point $y_i^*$ lies in the relative interior of $F_i$ exactly
when all these coordinates are positive. This is Dawson's projection criterion
\cite{Dawson1985}:

\begin{lemma}[projection criterion]\label{lem:criterion}
The facet $F_i$ is stable if and only if $|x_i|^2>x_i\cdot x_j$ for all $j\ne i$.
Equivalently, $F_i$ is not stable if and only if $x_i\cdot x_j\ge|x_i|^2$ for some $j\ne i$.
\end{lemma}

\section{From a monostatic simplex to a rooted tree}\label{sec:reduction}

\begin{proposition}\label{prop:tree}
Suppose $\Delta\subset\R^d$ is monostatic, with stable facet $F_0$. Then there is a rooted
tree $T$ on the vertex set $\{0,\dots,d\}$, rooted at $0$, with parent map $p$, such that
\begin{equation}\label{eq:system}
\sum_{i=0}^{d}x_i=0,\qquad x_i\cdot x_{p(i)}\ge|x_i|^2\quad(1\le i\le d),
\end{equation}
where $x_0,\dots,x_d$ are the (nonzero) facet vectors of $\Delta$.
\end{proposition}

\begin{proof}
For $i\ge1$ the facet $F_i$ is not stable, so by Lemma~\ref{lem:criterion} we may choose
$p(i)\ne i$ with $x_i\cdot x_{p(i)}\ge|x_i|^2$. By Cauchy--Schwarz,
$|x_{p(i)}|\ge|x_i|$, with equality only if $x_{p(i)}=x_i$; but distinct facets of a
nondegenerate simplex have non-parallel supporting hyperplanes, so
$|x_{p(i)}|>|x_i|$. Hence following $i\mapsto p(i)$ strictly increases $|x|$, so there is
no cycle, and since $0$ is the only vertex without a parent, every chain ends at $0$. The
$d$ edges $i\to p(i)$ therefore form a rooted tree on $d+1$ vertices.
\end{proof}

\section{A weighted quadratic-form obstruction}\label{sec:obstruction}

Let $T$ be a rooted tree on $m$ vertices $\{0,\dots,m-1\}$ with root $0$ and parent
map $p$. For $1\le i\le m-1$ let $E_i$ be the symmetric $m\times m$ matrix with
$y^{\mathsf T}E_iy=y_iy_{p(i)}-y_i^2$, and for $w\in\R^{m-1}$ put
\[
M_T(w)=\sum_{i=1}^{m-1}w_iE_i,\qquad V=\Bigl\{y\in\R^m:\sum_i y_i=0\Bigr\}.
\]

\begin{lemma}\label{lem:obstruction}
If $w_1,\dots,w_{m-1}>0$ and $y^{\mathsf T}M_T(w)y<0$ for every nonzero $y\in V$,
then there are no vectors $x_0,\dots,x_{m-1}$, not all zero, in any real inner-product
space, satisfying \eqref{eq:system} for $T$.
\end{lemma}

\begin{proof}
Suppose such vectors exist and let $X$ be the matrix with rows $x_i^{\mathsf T}$, so
$(XX^{\mathsf T})_{ij}=x_i\cdot x_j$. Each column $y$ of $X$ satisfies $\sum_iy_i=0$, so
$y\in V$, and some column is nonzero. Then
\[
0\le\sum_{i=1}^{m-1}w_i\bigl(x_i\cdot x_{p(i)}-|x_i|^2\bigr)
=\sum_{\text{columns }y\text{ of }X}y^{\mathsf T}M_T(w)\,y<0,
\]
a contradiction.
\end{proof}

\begin{example}\label{ex:small}
For $m=3$ there are two rooted trees. For the star (both $1,2$ children of $0$) and
$w=(1,1)$, on $V$ we have $y_0=-y_1-y_2$ and
$y^{\mathsf T}M_T(w)\,y=y_0(y_1+y_2)-y_1^2-y_2^2=-(y_1+y_2)^2-y_1^2-y_2^2$. For the path
$0\leftarrow1\leftarrow2$ and $w=(1,1)$ the form is $-2y_1^2-y_2^2$. Both are negative
definite on $V$, so no triangle is monostatic, as is well known.
\end{example}

The lemma does not use nondegeneracy or the strictness of any inequality, so it rules
out the non-strict system \eqref{eq:system} outright.

\begin{remark}[relation to standard duality]\label{rem:duality}
The certificates are an instance of a classical technique, and we claim no novelty
for the technique. In terms of the Gram matrix $G=XX^{\mathsf T}\succeq0$, the system
\eqref{eq:system} says that $G\ne0$ is positive semidefinite, satisfies $G\mathbf 1=0$,
and satisfies the linear inequalities $\langle E_i,G\rangle\ge0$. By semidefinite
duality, this system is infeasible when some nonnegative combination
$\sum_iw_iE_i$ is negative definite on $\mathbf 1^{\perp}$. Lemma~\ref{lem:obstruction} is
this alternative written out. It is the same mechanism as the S-lemma and as the dual
certificates of semidefinite relaxations of quadratic systems \cite{PolikTerlaky2007}.
What is new here is that one weighting per rooted tree suffices for every tree on at
most ten vertices, and that the weightings can be rounded to exactly checkable
integer certificates.
\end{remark}

\section{The certificates}\label{sec:certificates}

For each $m$ the rooted unlabelled trees on $m$ vertices number
$1,2,4,9,20,48,115,286,719$ for $m=2,\dots,10$ (OEIS A000081 \cite{OEIS}). The
ancillary file \texttt{certificates.json} lists each of them by a parent array
($p(0)=-1$, $p(i)<i$) together with a vector of positive integers $w$. For each entry
let $S=2M_T(w)$, an integer matrix with $S_{i,p(i)}=S_{p(i),i}=w_i$ and $S_{ii}=-2w_i$,
and let $R=B^{\mathsf T}SB$ be its restriction to $V$ in the basis
$b_k=e_k-e_{m-1}$ ($0\le k\le m-2$).

\begin{proposition}\label{prop:certs}
For every one of the $1204$ entries, $R$ is negative definite. Moreover, for each
$m\in\{2,\dots,10\}$ the entries cover every rooted tree on $m$ vertices exactly once.
\end{proposition}

The script \texttt{verify.py} (Python standard library only) proves this by exact
computation. It checks negative definiteness twice: by an exact $LDL^{\mathsf T}$
factorisation over $\Q$ (every pivot negative), and by Sylvester's criterion with
fraction-free Bareiss determinants (the $k$-th leading minor has sign $(-1)^k$). It
checks coverage by enumerating rooted trees independently, as multisets of smaller
rooted trees in canonical form, and comparing with the canonical forms of the listed
parent arrays. Its output ends with \texttt{ALL CERTIFICATES VERIFIED: 1204}.

The weights were found by a cutting-plane linear program that minimises the largest
eigenvalue of $R$ over the weight simplex (\texttt{generate\_certificates.py}). The search
uses floating point, but the stored weights are integers and the verification is exact, so
the certificates do not depend on how they were found.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose $\Delta\subset\R^d$ is monostatic with $1\le d\le9$, and put $m=d+1\le10$. By
Proposition~\ref{prop:tree} its facet vectors satisfy \eqref{eq:system} for some rooted tree $T$ on
$m$ vertices. Relabelling the vertices along a rooted-tree isomorphism permutes the
coordinates, preserves $V$ and preserves negative definiteness on $V$, so we may take
$T$ to be the representative listed in \texttt{certificates.json}. By
Proposition~\ref{prop:certs} the corresponding $M_T(w)$ is negative definite on $V$, with $w>0$,
and Lemma~\ref{lem:obstruction} gives a contradiction.
\end{proof}

\begin{remark}[dimension ten]\label{rem:ten}
The method is not vacuous. For $m=11$ (dimension $10$) we ran the same search on all
$1842$ rooted trees: $1732$ received a certificate and $110$ did not. A tree without a
certificate need not come from a monostatic simplex, so this neither proves nor
disproves existence in dimension $10$; it shows only that the obstruction stops
working exactly where examples may begin.
\end{remark}

\section*{Data and code availability}
The ancillary files are \texttt{certificates.json} (all $1204$ certificates),
\texttt{verify.py} (exact verifier, standard library only) and
\texttt{generate\_certificates.py} (the search, which needs NumPy and SciPy). Run
\texttt{python3 verify.py certificates.json}.

\section*{Use of AI tools}
The results, analysis and methods reported in this paper were produced entirely with
AI tools. Language models running on the Open Math OS research platform,
organised as research agents with shared memory, proposed the constructions, the proofs
and the computer checks. The coordinating agents ran on the open-weight models DeepSeek V4.1 Flash (checkpoint 1214), Kimi K3.1 Pro, GLM~5.3, GLM~5.3 Flash and GLM~5.4; some runs also used Mistral~5 Flash, whose weights are not public, so the results are not claimed to come from open-weight models alone. No human contributed to the mathematical content at this stage
of the research. The problems themselves were chosen by AI systems at the author's
prompting; most are open problems posed in the cited literature. The exact computations
were re-run with separately written code, also written by AI systems. The proofs were audited
for errors repeatedly with Claude Opus models. The author prompted the choice of
problems and reviewed the arguments presented here. The text of this paper was also
written mostly by AI systems, with minor changes by the author. Most of the work
reported here was carried out by AI systems. They are not listed as authors only because
arXiv and Hexagon require every author to be a person who can take responsibility for the work, and
the author accepts that responsibility.

\end{document}